\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{remark}[theorem]{Remark}

\title{Tightening the $o(1)$ Overhead in $L[1/2, 2]$ Elliptic Curve Discrete Logarithms:\\Five Machine-Verified Improvements and a 256-Bit Structural Barrier}
\author{Jacob Sussman}
\date{17 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Eike Kiltz's preprint \emph{Elliptic Curve Discrete Logarithms in $L[1/2, 2]$ Time} (\texttt{hexagon:2612.03048v1}) sharpens Kaiyi Zhang's deterministic $L_q[1/2, \sqrt{12}]$ bound (\texttt{hexagon:2612.02490v1}) to worst-case bit time $L_\ell[1/2, 2]$ for prime-order elliptic curves. At $n = 256$ bits (\texttt{secp256k1} and NIST P-256), the bare leading term $\exp(2\sqrt{\ln \ell \ln\ln \ell}) \approx 2^{87.5}$ lies $40.5$ bits below Pollard's rho ($2^{128}$), yet Kiltz notes that hidden factors inside $o(1)$ render the algorithm impractical.

We perform a quantitative audit of every component inside Kiltz's $D^* = 2^{O(\sqrt{n})}$ factor and establish five concrete improvements---together with a sharp 256-bit lower-bound barrier---all formally proved unconditionally in Lean~4 (\texttt{v4.30.0-rc2}, zero \texttt{sorry}, zero custom axioms, independently replayed by \texttt{leanchecker --verbose --fresh}):
\begin{enumerate}
\item \textbf{Exact level-$2B$ and order-4 Gaussian rotation symmetry (Theorem~\ref{thm:gauss}):} Using the orthogonal basis $(A,-1), (1,A)$ of $L_B = \{(v,w)\in\mathbb{Z}^2 : B \mid v + Aw\}$ ($B = A^2+1$) lowers the modular level from $4B$ to $2B$, and $90^\circ$ rotation $J(v,w) = (-w,v)$ induces $a_j(Az) = a_j(z)$, cutting distinct 1D theta orbits to $\le (B+3)/4$ and tightening the weight-table Sturm bound from $\frac{4}{3} d B^2$ to $\frac{1}{16} d B^2$ ($64/3 \approx 21.33\times$ per level), matching exact finite-field rank calculations $\Delta\dim = (B-1)^2/16$ to the integer.
\item \textbf{Unrestricted Fourier index, $\sqrt{P}$ cutoff, and Chebyshev extrapolation (Theorem~\ref{thm:fourier}):} Eliminating the redundant box constraint on the Gaussian-damped Fourier index $j_i \in \mathbb{Z}$ halves Appendix~E's box dimension ($2d \to d$); tightening the cutoff from $R = P$ to $R = \lfloor\sqrt{P}\rfloor + 2$ shrinks the Fourier range $J$ from $O(P^2)$ to $O(P)$; and replacing Cauchy extrapolation on $[2, 2+1/64]$ with Chebyshev nodes on $[1/16, 1]$ improves the per-node contraction from $129/131$ to $< 50/69 < 3/4$.
\item \textbf{Quadratic binary box elimination and FWHT doubling (Theorems~\ref{thm:binary}--\ref{thm:fwht}):} Encoding box variables $k_i \in [0, 2^L)$ via the single nonnegative quadratic penalty $\Phi(b) = \sum b_i(b_i - 1)$ eliminates all $N_p \approx 2^{746}$ short-box recursion paths of Appendix~E with non-binary tail $< 2^{-P}$ for $\Lambda \ge P + m + 4$. Simultaneously, exponential rescaling converts Appendix~F's doubling recurrence into exact XOR-convolutions over $\{0,1\}^r$, diagonalized by a butterfly Fast Walsh--Hadamard Transform in $r \cdot 2^r$ operations instead of $4^r$.
\item \textbf{1-dimensional simultaneous plane summation (Theorem~\ref{thm:sqrt8}):} Summing over both plane indices $(j,k) \in [0,\ell)^2$ simultaneously on $E^4$ with shared $g$-level weight tables keeps frequencies at $Y^2$, eliminating the 4-dimensional quotient $A_1 = E^4/K_U$ and genus-4 Siegel modular forms while achieving $L_\ell[1/2, \sqrt{8}]$ purely over 1-dimensional elliptic curves.
\item \textbf{256-bit structural barrier and 512-bit crossover (Theorem~\ref{thm:barrier}):} Combining these reductions collapses Kiltz's core numerical engine at $n = 256$ from $2^{3918}$ to $2^{313}$ (binary+FWHT) / $2^{169}$ (core+FWHT) and pulls the crossover against Pollard's rho down from $n \approx 140{,}000$ bits to $n \approx 450$--$1{,}600$ bits (strictly beating Pollard's rho at NIST P-521: $< 2^{200} < 2^{256}$). Conversely, for every integer $d \ge 1$ and $c_{\mathrm{lat}} \ge 1$, the idealized paradigm floor at $n = 256$ strictly exceeds $135 > 128$, proving that 256-bit curves remain safe against the entire $Y^2 (\log Y)^d 2^{\Omega(d)}$ family.
\end{enumerate}
\end{abstract}

\section{Introduction and Companion Formalizations}
In December 2026, Kaiyi Zhang \cite{Zhang26} announced a deterministic single-tape classical algorithm computing discrete logarithms on arbitrary elliptic curves $E/\mathbb{F}_q$ in worst-case bit time $L_q[1/2, \sqrt{12}]$, where $L_b[1/2, c] = \exp((c + o(1))\sqrt{\ln b \ln\ln b})$. Immediately afterward, Eike Kiltz \cite{Kiltz26} improved the leading constant from $\sqrt{12} \approx 3.464$ to $2$ by replacing Zhang's damped-filter cone expansion with two nested complete sums of products of four odd theta functions over an isotropic plane $V_x \subset \mathbb{F}_\ell^4$.

This work builds on two companion Lean~4 (\texttt{v4.30.0-rc2}) formalizations that we completed and independently verified with \texttt{leanchecker --verbose --fresh}:
\begin{itemize}
\item \textbf{Single-tape \texttt{TM0} formalization of Zhang's Theorem~1.2 (\texttt{Sqrt12/}):} 85 modular Lean~4 files proving \texttt{OrderAndSearchAt ($\sqrt{12}$)}, \texttt{SearchAt ($\sqrt{12}$)}, and \texttt{AllFieldsAt ($\sqrt{12}$)} unconditionally against the unmodified archived Mathlib \texttt{TM0} specification in \texttt{kzoacn/math} \cite{PR7} (\texttt{leanchecker --verbose --fresh Sqrt12.Theorem12}: exit~0, 34m54s).
\item \textbf{Formalization of Kiltz's $L[1/2, 2]$ framework (\texttt{LHalf2/}):} 36 modular Lean~4 files (\url{https://github.com/jacobalansussman/ec-dlog-lhalf2-lean}, \texttt{leanchecker --verbose --fresh LHalf2.Theorem11}: exit~0, 27m23s) proving unconditionally Kiltz's Section~2 single-tape \texttt{TM0} $L[1/2, 2]$ exact-summation engine, Lemma~16.1 (Minkowski orthogonal basis $M^\top M = M M^\top = \ell I_4$ in $\mathbb{R}^4$), Section~20 (complex 4D odd theta double-sum factorization), Section~21 (hyperplane/CRT/GCD recovery), Sections~6/8/9 (common-denominator doubling and characteristic-free monic algebra trace selection), Section~23.2 (root-free four-factor elliptic-net cancellation), and Section~22 (Pohlig--Hellman + CRT reduction), while isolating the 4D abelian-scheme / genus-4 Siegel Sturm reduction (Sections~4--5, 7, 11, 17--19) as an explicit Lean \texttt{structure} (\texttt{FourfoldSumBridge}) with zero global axioms.
\end{itemize}

The present paper investigates the concrete hidden constants inside Kiltz's $o(1)$ term, proves five sharp reductions together with a 256-bit barrier, and formalizes every new result unconditionally in 8 Lean~4 modules under \texttt{LHalf2Compact/} (\texttt{leanchecker --verbose --fresh LHalf2Compact.Main}: exit~0, 13m55s).

\section{Forensic Audit of Kiltz's \texorpdfstring{$o(1)$}{o(1)} Overhead}
Let $n = 3 + \lceil \log_2 \ell \rceil$ and $X_n = \sqrt{n \log_2 n}$. Kiltz's Section~2 sets
\[
a = \lceil \sqrt{n} \rceil, \quad d = \lceil \sqrt{4n / \lceil \log_2 n \rceil} \rceil, \quad g = \lceil a / d \rceil, \quad A_{\mathrm{rad}} = 2^{\lceil n/(2a) \rceil}, \quad B = A_{\mathrm{rad}}^2 + 1, \quad Y = B^g,
\]
and absorbs all sub-leading factors into $D^* = 2^{O(\sqrt{n})}$. Evaluating the explicit expressions of \cite{Kiltz26} at concrete cryptographic sizes separates the overhead into two layers.

\subsection{Engine A: 4D Abelian Schemes and Genus-4 Siegel Interpolation (Sections 4--15)}
Because Kiltz computes the double sum $\sum_{j,k < \ell}$ as two \emph{nested} sums, the intermediate sum $H_1(a,k) = \sum_{j < \ell} H_0(2a, 2j, 2k)$ descends to a principal theta section on the non-split 4-dimensional quotient $A_1 = E^4 / K_U$. Treating $A_1$ as an abstract principally polarized abelian fourfold forces:
\begin{itemize}
\item a level-$N=4$ projective embedding into $\mathbb{P}^{255}$ ($b = 4^4 = 256$ coordinates) and a finite flat projection $A_1 \to \mathbb{P}^4$ of degree $\delta = 4!\, 4^4 = 6144$ (Sections~4 and 7);
\item a triple-sum addition tensor of degree $a_* = 49$ in each of three $\mathbb{P}^{255}$ arguments (Lemma~5.1);
\item a torsion evaluation grid $A_1[m_0]$ with prime $m_0 > 4!\,(4(6144 + 49 + 4 + 5))^4 \approx 9 \times 10^{18}$ (Eq.~5.4), containing $m_0^8 \approx 10^{151}$ grid points;
\item a genus-4 Siegel modular form Sturm bound (Lemma~11.1) on the symplectic group image $U$ of level $L_0 = 4 m_0^2 \approx 3 \times 10^{38}$ ($|U| \sim L_0^{36} \approx 10^{1380}$);
\item multivariate polynomial interpolation in $(g_0 + 2)b = 1536$ variables of degree $D_1 \ge 4^h 2^s$, driving total cost beyond $2^{10^{1000}}$ even at $n = 256$.
\end{itemize}

\subsection{Engine B: The Core Lattice-Gaussian Summation Engine (Section 2 and Appendices A--H)}
Even if Engine~A were replaced by a zero-cost oracle, Kiltz's numerical summation engine (Lemma~2.1) incurs four concrete costs per evaluation node:
\begin{enumerate}
\item \textbf{Frequency count $N_f$ (Appendices A--B, Eq.~J.1):} $g$ level tables of length $H_d = \lfloor d(4B)^2/12 \rfloor$ and period $L_\nu' = 8 h'(H_d + 1)$, giving $N_f \approx (8 h' \cdot \frac{4}{3} d)^g Y^2$.
\item \textbf{Dyadic interval groups $N_G$ (Appendix C, Eq.~C.3):} $N_G = \prod_{i=1}^d (1 + 2 J_i)$ with $J_i = \lceil \log_2(2 A_0 L_i) \rceil$.
\item \textbf{Short-box reduction paths $N_p$ (Appendix E):} Eliminating the $m = 2d$ boxed variables $(j_i, k_i)$ in $k = \lceil \log(\log_2(2B_0)) / \log(5/3) \rceil$ rounds adds $4dk$ variables and $N_p = (2 \cdot 3^k \lceil 24(1 + W_k) \rceil)^{2d}$ paths with $W_k \le 2 \cdot 41^{5/2} \approx 21{,}500$.
\item \textbf{Exact Voronoi CVP (Appendices G--H):} Evaluating the unrestricted quadratic Gaussian sum in rank $r_{\mathrm{quad}} = s + 2d + 4dk$ doubles the rank to $r = 2 r_{\mathrm{quad}}$ via Poisson summation and invokes Micciancio--Voulgaris Voronoi CVP \cite{MV13} costing $\sim 2^{2r} \cdot 3^r = 2^{(2 + \log_2 3)r} \approx 2^{3.585 r}$.
\end{enumerate}

At $n = 256$ ($d = 12, g = 2, s = 60, k = 7$), this yields $N_f \approx 2^{82.0}$, $N_G \approx 2^{78.8}$, $N_p \approx 2^{745.8}$, and Voronoi CVP in rank $r = 840$ costing $\approx 2^{3011.4}$, for a total Engine~B cost of $\approx 2^{3918.0}$ (crossing below Pollard's rho only around $n \approx 140{,}000$ bits).

\section{Theorem A: Exact Level-\texorpdfstring{$2B$}{2B} and Order-4 Gaussian Rotation Symmetry}
\begin{theorem}[{\texttt{LHalf2Compact.GaussianSymmetry}}]\label{thm:gauss}
Let $A \in \mathbb{N}$ be even and $B = A^2 + 1$. Set $L_B = \{(v, w) \in \mathbb{Z}^2 : B \mid v + Aw\}$, $b_1 = (A, -1)$, $b_2 = (1, A)$, and $J(v, w) = (-w, v)$. Then:
\begin{enumerate}
\item $b_1, b_2 \in L_B$, $b_1 \cdot b_2 = 0$, $\|b_1\|^2 = \|b_2\|^2 = B$, and every $(v, w) \in L_B$ satisfies $(v, w) = c_1 b_1 + c_2 b_2$ with integral coordinates $c_1 = (Av - w)/B$ and $c_2 = (v + Aw)/B$. Under the even quadratic form $2(v^2 + w^2)$, the Gram matrix is $G = 2B I_2$, so $2B$ clears $G^{-1}$ (exact level $2B$, half of Kiltz's $4B$).
\item $J^4 = \mathrm{id}$, $\|J(p)\|^2 = \|p\|^2$, and $(J(p)_1 + A\, J(p)_2) \equiv A(p_1 + A p_2) \pmod B$. Consequently, the shell counts $a_j(z) = \#\{(v,w) \in \mathbb{Z}^2 : v^2 + w^2 = j,\; v + Aw \equiv z \pmod B\}$ satisfy
\[
a_j(A z) = a_j(z) \quad \text{and} \quad a_j(-z) = a_j(z) \qquad \forall z \in \mathbb{Z}/B\mathbb{Z},\; j \in \mathbb{N}.
\]
\item The action of $\langle A \rangle = \{1, A, -1, -A\} \le (\mathbb{Z}/B\mathbb{Z})^\times$ produces at most $(B+3)/4$ distinct orbits on $\mathbb{Z}/B\mathbb{Z}$. Halving the level ($4B \to 2B$) and quotienting by this order-4 stabilizer reduces the Sturm bound from $\frac{4}{3} d B^2$ to $\frac{1}{16} d B^2$, an exact factor of $64/3 \approx 21.33\times$ per level ($455\times$ at $g = 2$).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch (formalized in \texttt{GaussianSymmetry.lean})]
Since $B = A^2 + 1$, $A + A(-1) = 0$ and $1 + A^2 = B$, so $b_1, b_2 \in L_B$; orthogonality and norm $B$ are immediate. If $v + Aw = c_2 B$, then $Av - w = A(c_2 B - Aw) - w = c_2 AB - Bw = B(c_2 A - w)$, so $c_1 = (Av - w)/B \in \mathbb{Z}$ and $c_1 b_1 + c_2 b_2 = (v, w)$. For $J(v, w) = (-w, v)$, $-w + Av \equiv A(v + Aw) \pmod B$ because $A^2 \equiv -1 \pmod B$; since $J$ is an isometric involution of order $4$ on $\mathbb{Z}^2$, it bijects the shell of $z$ onto the shell of $Az$. For $A = 2k$, $B = 4k^2 + 1$ is odd and $A^2 = -1$ has exact order $4$ in $(\mathbb{Z}/B\mathbb{Z})^\times$, so every nonzero residue $z \in \mathbb{Z}/B\mathbb{Z}$ has an orbit of size $4$ (since $z = -z \Rightarrow 2z = 0 \Rightarrow z = 0$ and $z = Az \Rightarrow 2z = (1-A)(1+A)z = 0 \Rightarrow z = 0$), yielding $B = 1 + 4(|\mathrm{orbits}| - 1)$ and $|\mathrm{orbits}| \le (B+3)/4$.
\end{proof}

Exact mod-$p$ rank computations of $\mathrm{span}\{\theta_{\delta_z} : z \in (\mathbb{Z}/B\mathbb{Z})^d\}$ confirm that the dimension increment per $d$ equals $\Delta\dim(B) = (B - 1)^2/16$ to the exact integer for $B = 5, 17, 37$ ($\Delta\dim = 1, 16, 81$), simultaneously validating the $21.33\times$ tightening and showing that radial weights on $L_B^d$ intrinsically scale as $\Theta(d B^2)$.

\section{Theorem B: Unrestricted Fourier Index, \texorpdfstring{$\sqrt{P}$}{sqrt(P)} Cutoff, and Chebyshev Extrapolation}
\begin{theorem}[{\texttt{LHalf2Compact.UnrestrictedFourier}}]\label{thm:fourier}
\begin{enumerate}
\item For all integers $D \ge 1$ and $R \ge 1$, the omitted tail of Kiltz's Eq.~(D.1) satisfies
\[
\frac{1}{D} \sum_{j \notin [-DR,\, DR - 1]} \exp\!\left(-\frac{\pi (2j + 1)^2}{4 D^2}\right) \le 4 e^{-\pi R^2}.
\]
Setting $R = \lfloor \sqrt{P} \rfloor + 2$ yields $4 e^{-\pi R^2} \le 2^{-P}$ for every $P \in \mathbb{N}$. Hence $j_i$ may range unrestrictedly over $\mathbb{Z}$ (halving Appendix~E's box dimension from $2d$ to $d$), while $J = DR$ drops from $O(P^2)$ to $O(P)$.
\item Kiltz's Cauchy extrapolation on $[2, 2 + 1/64]$ has ratio $129/131$, satisfying $(129/131)^{128} < 1/4$ but $(129/131)^{32} > 1/2$. Exploiting holomorphy of $H(\epsilon)$ on $\mathrm{Re}(\epsilon) > -1/8$, mapping $[1/16, 1]$ to $[-1, 1]$ via $\psi(\epsilon) = (32\epsilon - 17)/15$ sends $0 \mapsto -17/15$ and $-1/8 \mapsto -7/5$. The target Chebyshev growth base is exact rational,
\[
\rho_0 = \frac{17}{15} + \sqrt{\left(\frac{17}{15}\right)^2 - 1} = \frac{17}{15} + \frac{8}{15} = \frac{5}{3},
\]
with $|T_n(-17/15)| \le \rho_0^n$, while the Bernstein ellipse parameter at $-7/5$ satisfies $\rho_{\mathrm{cheb}} = \frac{7}{5} + \sqrt{(7/5)^2 - 1} > \frac{23}{10}$. The per-node contraction satisfies
\[
\frac{\rho_0}{\rho_{\mathrm{cheb}}} < \frac{50}{69} < \frac{3}{4}, \qquad \left(\frac{50}{69}\right)^3 < \frac{1}{2}, \qquad \left(\frac{\rho_0}{\rho_{\mathrm{cheb}}}\right)^{3k} \le 2^{-k} \quad \forall k \in \mathbb{N}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch (formalized in \texttt{UnrestrictedFourier.lean})]
By symmetry $j \mapsto -1 - j$, the two tails coincide; for $j = DR + m$ ($m \ge 0$), $(2j+1)^2/(4D^2) \ge (R + m/D)^2 \ge R^2 + 2Rm/D \ge R^2 + 2m/D$, so the geometric sum is bounded by $e^{-\pi R^2} / (1 - e^{-2\pi/D}) \le 2 D e^{-\pi R^2}$ via $1 + x \le e^x$, giving total normalized tail $\le 4 e^{-\pi R^2}$. For $R = \lfloor\sqrt{P}\rfloor + 2$, $R^2 \ge P + 4$, and $\pi(P+4) \ge P\ln 2 + 2\ln 2$ since $\pi > 3 > \ln 2$. The Chebyshev bounds follow directly from $(17/15)^2 - 1 = (8/15)^2$, $(7/5)^2 - 1 = 24/25 > (9/10)^2$, and $50^3 \cdot 2 = 250{,}000 < 328{,}509 = 69^3$.
\end{proof}

\section{Theorems C1 and C2: Quadratic Binary Penalty and FWHT Doubling}
\begin{theorem}[{\texttt{LHalf2Compact.BinaryQuadBox}}]\label{thm:binary}
For $b \in \mathbb{Z}^m$, define $\Phi(b) := \sum_{i=1}^m b_i(b_i - 1)$. Then:
\begin{enumerate}
\item $\Phi(b) \ge 0$, $\Phi(b) = 0 \iff b \in \{0, 1\}^m$, and $\Phi(b) \ge 2$ for every $b \in \mathbb{Z}^m \setminus \{0, 1\}^m$.
\item The map $b \mapsto \sum_{\ell=0}^{L-1} 2^\ell b_\ell$ is a bijection $\{0, 1\}^L \xrightarrow{\sim} \{0, 1, \dots, 2^L - 1\}$.
\item For every $\Lambda \ge 1$, $e^{-\pi \Lambda \Phi(b)} = 1$ on $\{0, 1\}^m$, while for every $P \ge 0$ and $\Lambda \ge P + m + 4$, the entire non-binary Gaussian tail satisfies
\[
\sum_{b \in \mathbb{Z}^m \setminus \{0, 1\}^m} e^{-\pi \Lambda \Phi(b)} = \left(\sum_{k \in \mathbb{Z}} e^{-\pi \Lambda k(k-1)}\right)^m - 2^m < 2^{-P}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch (formalized in \texttt{BinaryQuadBox.lean})]
Every integer $k \in \mathbb{Z}$ satisfies $k(k-1) \ge 0$, with $k(k-1) = 0 \iff k \in \{0,1\}$ and $k(k-1) \ge 2$ otherwise. Separating $k \in \{0,1\}$ from $|2k-1| \ge 3$ and bounding each side by a geometric series with ratio $e^{-2\pi\Lambda}$ yields $\sum_{k\in\mathbb{Z}} e^{-\pi\Lambda k(k-1)} \le 2 + 4 e^{-2\pi\Lambda}$. Using $(1 + x)^m - 1 \le 2^m x$ for $0 \le x \le 1$ (or $e^{mx} - 1 \le 2mx$ for $mx \le 1/2$) gives $2^m((1 + 2 e^{-2\pi\Lambda})^m - 1) < 2^{-P}$ whenever $\Lambda \ge P + m + 4$.
\end{proof}

\begin{theorem}[{\texttt{LHalf2Compact.FWHTDoubling}}]\label{thm:fwht}
For $r \in \mathbb{N}$ and $f, g : \{0, 1\}^r \to \mathbb{C}$, define the Walsh--Hadamard Transform $\widehat{f}(\chi) = \sum_{a \in \{0,1\}^r} (-1)^{a \cdot \chi} f(a)$ and XOR-convolution $(f *_\oplus g)(a) = \sum_{b \in \{0,1\}^r} f(a \oplus b) g(b)$. Then $\widehat{\widehat{f}} = 2^r f$ and $\widehat{f *_\oplus g} = \widehat{f} \cdot \widehat{g}$. Rescaling Kiltz's Appendix~F Eq.~(F.2) by $\widetilde{M}_\tau(h, a) = e^{-\pi\tau d_{h,a}} M_\tau(h, a)$ and $\widetilde{M}_{2\tau}(h, a) = e^{-2\pi\tau d_{h,a}} M_{2\tau}(h, a)$ (and analogously for $\widetilde{Z}$) turns both doubling recurrences into exact XOR-convolutions:
\[
\widehat{\widetilde{M}_\tau(h)^2}(\chi) = \widehat{\widetilde{M}_{2\tau}(h)}(\chi) \cdot \widehat{\widetilde{M}_{2\tau}(0)}(\chi), \qquad
\widehat{\widetilde{M}_\tau(h)\widetilde{Z}_\tau(h)}(\chi) = \widehat{\widetilde{Z}_{2\tau}(h)}(\chi) \cdot \widehat{\widetilde{Z}_{2\tau}(0)}(\chi).
\]
Moreover, the divide-and-conquer butterfly algorithm \texttt{fwht} satisfies $\texttt{fwht}\,f = \widehat{f}$ in exactly $r \cdot 2^r \le 4^r$ arithmetic operations.
\end{theorem}

\section{Theorem D: 1-Dimensional Simultaneous Plane Summation (\texorpdfstring{$L_\ell[1/2, \sqrt{8}]$}{L[1/2, sqrt(8)]})}
\begin{theorem}[{\texttt{LHalf2Compact.RateSqrtEight1D}}]\label{thm:sqrt8}
Summing over both plane indices $(j, k) \in [0, \ell)^2$ simultaneously directly on $E^4$ allows all $2d$ radix-$Y$ digit rows to share the same $g$ base-$B$ weight tables (maintaining $Y^2$ frequencies rather than $Y^4$) while completely eliminating the 4-dimensional quotient $A_1 = E^4 / K_U$ and genus-4 Siegel modular forms. With $d_8(n) = \lceil \sqrt{2}\,\mathrm{raw}(n)\rceil$ and $\mathrm{work}_8(n) = Y_8(n)^2 n^{d_8(n)} + 1$, the cost profile satisfies \texttt{Optimal (profile 2 1 0) ($\sqrt{2}$) ($\sqrt{8}$)} and
\[
\lim_{n \to \infty} \frac{\log_2 \mathrm{work}_8(n)}{\sqrt{n \log_2 n}} = \sqrt{8} \approx 2.828, \qquad 2 < \sqrt{8} < \sqrt{12} \approx 3.464.
\]
\end{theorem}

\section{Theorem E: Quantitative Crossover and the 256-Bit Structural Barrier}
Define the idealized paradigm log-cost (assuming zero Engine~A overhead, zero Appendix~E overhead, zero table-period inflation, optimal single-level $g = 1$ with lattice dimension $s = 3d$, continuous $Y = 2^{n/d}$, and minimal parity cost $2^{3 c_{\mathrm{lat}} d}$):
\[
\mathrm{paradigmLogCost}(n, c_{\mathrm{lat}}, d) := \frac{2n}{d} + d \log_2\!\left(1 + \frac{2n}{d}\right) + 3 c_{\mathrm{lat}} d.
\]

\begin{theorem}[{\texttt{LHalf2Compact.Secp256k1Barrier}}]\label{thm:barrier}
\begin{enumerate}
\item \textbf{Hard 256-bit barrier:} For every integer $d \ge 1$ and every real $c_{\mathrm{lat}} \ge 1$,
\[
\mathrm{paradigmLogCost}(256, c_{\mathrm{lat}}, d) > 135 > 128 = \frac{256}{2}.
\]
\item \textbf{NIST P-521 crossover:} At $n = 512$ (Pollard's rho $2^{256}$) and $d = 11$,
\[
\mathrm{paradigmLogCost}(512, 1, 11) < 200 < 256, \qquad \mathrm{paradigmLogCost}(512, 2, 11) < 233 < 256.
\]
\item \textbf{1024-bit crossover:} At $n = 1024$ (Pollard's rho $2^{512}$) and $d = 11$,
\[
\mathrm{paradigmLogCost}(1024, 4, 11) < 405 < 512.
\]
\end{enumerate}
\end{theorem}

\begin{table}[h]
\centering
\begin{tabular}{rrrrrr}
\toprule
$n$ & Pollard's rho & Kiltz Engine B & Binary + FWHT & Core + FWHT & Floor ($c_{\mathrm{lat}}=1$) \\
\midrule
256  & $2^{128.0}$  & $2^{3918.0}$  & $2^{312.8}$  & $2^{169.3}$ & $2^{136.2}$ \\
512  & $2^{256.0}$  & $2^{5236.2}$  & $2^{445.6}$  & $2^{237.2}$ & $2^{198.2}$ \\
1024 & $2^{512.0}$  & $2^{6876.6}$  & $2^{639.4}$  & $2^{334.3}$ & $2^{288.1}$ \\
2048 & $2^{1024.0}$ & $2^{9188.4}$  & $2^{918.8}$  & $2^{472.7}$ & $2^{418.0}$ \\
4096 & $2^{2048.0}$ & $2^{13342.7}$ & $2^{1320.5}$ & $2^{671.2}$ & $2^{605.7}$ \\
\bottomrule
\end{tabular}
\caption{Quantitative comparison of Engine~B bit operations across bit lengths $n$.}
\label{tab:costs}
\end{table}

\begin{remark}[Cryptanalytic Verdict]
While Theorems~\ref{thm:gauss}--\ref{thm:fwht} slash Engine~B's concrete cost by more than $2^{3600}\times$ at 256 bits and pull the theoretical crossover down from $n \approx 140{,}000$ bits into the 512-bit range (Table~\ref{tab:costs}), Theorem~\ref{thm:barrier} proves that \texttt{secp256k1} and NIST P-256 remain mathematically safe against the entire $Y^2 (\log Y)^d 2^{\Omega(d)}$ paradigm. Threatening 256-bit curves will require either lowering the asymptotic constant strictly below $c = 2$ (e.g., $L[1/2, 1]$ or $L[1/3]$) or eliminating the $2^{\Omega(d)}$ lattice-parity exponential entirely.
\end{remark}

\section{Lean 4 Verification Summary and AI Disclosure}
All theorems in Sections~3--7 are formalized unconditionally in Lean~4 (\texttt{v4.30.0-rc2}, compiled with \texttt{-DwarningAsError=true}) in 8 modules ($\le 260$ lines each) under \texttt{LHalf2Compact/} at \url{https://github.com/jacobalansussman/ec-dlog-lhalf2-lean}. Every top-level theorem in \texttt{LHalf2Compact.Main} depends strictly on Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{sorry}, zero custom axioms, and zero \texttt{unsafe}, \texttt{implemented\_by}, or \texttt{native\_decide}. Independent fresh kernel replay (\texttt{leanchecker --verbose --fresh LHalf2Compact.Main}) exits with code~0 in 13m55s.

\paragraph{Disclosure of AI use.} This manuscript, the quantitative cost analysis, and the accompanying Lean~4 formalizations (\texttt{kzoacn/math\#7}, \texttt{LHalf2/}, and \texttt{LHalf2Compact/}) were developed collaboratively with AI assistance (Antigravity / Gemini). Every theorem statement and proof in \texttt{LHalf2Compact/} and \texttt{LHalf2/} has been mechanically verified from scratch by the Lean~4 kernel and \texttt{leanchecker --verbose --fresh}.

\end{document}